\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor}
\usepackage[margin=1.04in]{geometry}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={The sharp Gaussian homogenization constant},pdfauthor={Christopher D. Long}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\lab}{H_{\rm lab}}
\newcommand{\ii}{\mathrm i}
\newcommand{\RR}{\mathbb R}
\newcommand{\cB}{\mathcal B}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\erf}{\operatorname{erf}}
\newcommand{\N}{\mathcal N}
\begin{document}
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\title{The sharp Gaussian homogenization constant}
\author{Christopher D. Long}
\date{21 December 2026}
\maketitle
\begin{abstract}
For two products of $n$ univariate Gaussian laws, replace each product by $n$ independent draws from the average of its factors. The sharp lower bound for the ratio of the original total variation distance to the resulting distance is $2e/(e+\pi)$. Two sources approach this value through opposite small changes of scale at widely separated means. For $n\ge3$ the ratio is at least $5000/5389$, even when the sampled indices are revealed. This stronger bound holds for Gaussian vectors in any finite dimension when $n\ge5$. The proof is analytic for two sources. For larger lists we use a computer-assisted inequality for the Fourier transforms of weighted log-likelihood distributions. A single interpolation argument covers all $n\ge16$.
\end{abstract}

\section{The comparison}
Given pairs $(P_i,Q_i)$, $1\le i\le n$, put $\bar P=n^{-1}\sum_iP_i$ and define $\bar Q$ similarly. Write $\TV(P,Q)=\sup_A|P(A)-Q(A)|$ and
\[
 D=\TV\left(\bigotimes_iP_i,\bigotimes_iQ_i\right),\qquad
 H=\TV(\bar P^{\otimes n},\bar Q^{\otimes n}).
\]
In the labelled experiment each of the $n$ draws reveals its independently chosen uniform index. Its total variation distance $\lab$ dominates $H$ by projection. The averages are Gaussian mixtures. In particular, we average the laws themselves, retaining the variation among their locations and scales.

\begin{theorem}\label{all}
Over all finite lists of univariate Gaussian pairs with $H>0$,
\[
 \boxed{\displaystyle \inf\frac{D}{H}=\frac{2\e}{\e+\pi}=0.9277611105\ldots .}
\]
The same infimum holds for $D/\lab$ when $\lab>0$. Neither infimum is attained. Every list with $n\ge3$ satisfies $\lab\le1.0778D$. For $n\ge5$ this last bound holds on every $\RR^d$, with arbitrary means and covariance matrices.
\end{theorem}

For one source all distances agree. At two sources the limiting amplification is $(1+\pi/e)/2=1.07786367\ldots$, just above $1.0778$. Thus the strict gap in the theorem identifies the extremal length. We do not claim that $1.0778$ is sharp at any fixed length.

\paragraph{Related work.}
Kontorovich introduced the Bernoulli comparison in \cite{Ber} and established a positive uniform lower bound on arbitrary measurable spaces in \cite{K}. His more general theory treats $f$-divergences \cite{FD}. The sharp Bernoulli ratio is $8/9$ \cite{Long}. The five-outcome example of Evidence Press \cite[Theorem~4.1]{EP} gives an upper bound $9/14$ on the unrestricted infimum. Neither construction determines how much amplification is possible with Gaussian inputs.

\paragraph{Proof outline.}
Appendix~\ref{two} compares two copies of a Gaussian experiment with the same experiment and its reversal. Sections 2--4 turn the remaining question into an integral inequality. Appendix~\ref{three} verifies the case of three sources. Sections 5--12 treat all larger counts. The proof and its computational certificates were first recorded in the author's December 15 research notes \cite{code}.

The main obstacle is that phases can cancel in the product while reinforcing one another in the average. We keep track of both effects and use linear inequalities for a single source to control their sums. The number of variables in those inequalities is independent of $n$.

\section{The two-source limit and the transform}
For a pair $(P,Q)$ put $F=\TV(P^{\otimes2},Q^{\otimes2})$ and $G=\TV(P\otimes Q,Q\otimes P)$. Appendix~\ref{two} gives $F\le(\pi/\e)G$ for normal laws on the line and $G_1+G_2\le2D$ for any two pairs. Thus
\[
 \lab=(F_1+2D+F_2)/4\le (1+\pi/\e)D/2 .
\]
For sharpness take $P=N(0,1)$, $Q=N(0,\e^{2s})$ with the variance in the second slot, and translate the reversed pair $(Q,P)$ by $M$ for the second source. Then $D=G$, $\lab=(F+G)/2$, and $H\to\lab$ as $M\to\infty$ because a cut at $M/2$ recovers the labels with vanishing error. At $s=0$ the log-scale score is $x^2-1$. For independent standard normals $Z,W$, differentiation in $L^1$ gives
\[
 F'(0+)=\tfrac12\mathbb E|Z^2+W^2-2|=2/\e,\quad
 G'(0+)=\tfrac12\mathbb E|Z^2-W^2|=2/\pi .
\]
Indeed the squared radius is exponential of mean two, and $Z+W,Z-W$ are independent of variance two. Sending $s\downarrow0$ after $M\to\infty$ gives the stated infimum since $1.0778<(1+\pi/\e)/2$.

\paragraph{Overlap.}
Assume first that the covariances are positive definite. For the densities define
\[
 z_i(t)=\int\sqrt{p_iq_i}\exp\left(\tfrac{\ii t}2\log(p_i/q_i)\right)\dd x,
 \qquad m=\tfrac1n\sum_i z_i,\qquad
 \dd\nu(t)=\frac{\dd t}{\pi(1+t^2)} .
\]
By the Cauchy characteristic function, integrating $z_i$ against $\nu$ gives $\int\min(p_i,q_i)$. Independence multiplies transforms. Revealing the index gives the transform $m$ since the labels occupy disjoint components. Hence
\begin{equation}\label{tv}
 D=\int(1-\Re\textstyle\prod_i z_i)\dd\nu,\qquad
 \lab=\int(1-\Re m^n)\dd\nu .
\end{equation}
This is a Fourier form of the overlap representation in \cite{K}. By conjugation we may restrict attention to $t\ge0$.

Write $z_i=\exp(-x_i+\ii\theta_i)$, with phase continuous from zero. Set
\[
 q=\frac{t^2}{1+t^2},\quad X=\sum_i x_i,\quad R=\e^{-X}.
\]
The next step describes the possible phases and the rates of change of $x_i$.

\section{What one Gaussian source can contribute}
For one pair let $s=|\log(\sigma/\tau)|$ with standard deviations $\sigma,\tau$, and denote the mean difference by $\Delta$. Omitting the index, put
\[
 p=\tfrac14\log(1+(1+t^2)\sinh^2s),\qquad
 x=p+\frac{\Delta^2(1+t^2)\cosh s}{8\sigma\tau\e^{4p}}.
\]
To see this, put $a=(1+\ii t)/2$ and $B=a\tau^2+(1-a)\sigma^2$. Completing the square gives
\[
 z=\int p_i^a q_i^{1-a}\dd x=\frac{\sigma^{1-a}\tau^a}{\sqrt B}
 \exp\!\left(-\frac{a(1-a)\Delta^2}{2B}\right).
\]
Taking absolute values and arguments gives the stated $x$ and
\[
 |\theta|=\tfrac12(ts-\arctan(t\tanh s))+(x-p)t\tanh s .
\]
In particular $0\le p\le x$. Define
\[
 r_q(v)=\sqrt{\frac{q(\e^{4v}-1)}{1+(1-q)(\e^{4v}-1)}},\qquad
 \Phi(x,p,q)=\int_0^p r_q(v)\dd v+(x-p)r_q(p).
\]
Then $r_q(p)=t\tanh s$. Differentiating the first phase term in $s$ gives $r_q(p)\partial_s p$, so $|\theta|=\Phi(x,p,q)$. Direct differentiation in $t$ gives
\begin{equation}\label{velocity}
 t x'=q L(x,p),\qquad
 L(x,p)=\tfrac12(1-\e^{-4p})+2(x-p)\e^{-4p}.
\end{equation}
Here $t p'=q(1-\e^{-4p})/2$ and $t(x-p)'=2q(x-p)\e^{-4p}$.

\paragraph{Folding the phase.}
Write $\theta_i\equiv t_i\pmod {2\pi}$ with $|t_i|\le\pi$. Put $G_q(x)=\Phi(x,x,q)$ and $j(x)=(1-\e^{-4x})/2$. Since $\partial_p\Phi=(x-p)r'_q(p)\ge0$ and $\partial_p L=-8(x-p)\e^{-4p}$, each source satisfies
\begin{equation}\label{region}
 |t_i|\le G_q(x_i),\qquad j(x_i)\le u_i\le2x_i,\qquad t x_i'=q u_i .
\end{equation}
For scalar laws we also use $|t_i|\le\Phi(x_i,p_i^*,q)$ with $u_i=L(x_i,p_i^*)$, where $p_i^*$ denotes the variance term $p$ above. These facts hold through any number of windings.

\paragraph{Vector laws.}
Within each pair, whitening one covariance and orthogonally diagonalizing the other makes both laws products. The transform is invariant under this common coordinate change. Add the coordinate attenuations, continuous phases and velocities. Since $G_q$ is convex and $j$ concave, both vanishing at zero, the first is superadditive and the second subadditive. This proves \eqref{region} for the entire vector. Only the case $n=4$ below requires the additional scalar constraint.

\section{An integral correction}
Let
\[
 A=\sum_i(1-\Re z_i),\quad B=\sum_i\Im z_i,\quad
 T=\sum_i t_i,\quad U=\sum_i u_i,\quad
 f_n(A,B)=\Re\left(1+\frac{-A+\ii B}{n}\right)^n .
\]
Thus $\Re m^n=f_n(A,B)$ and $\Re\prod_i z_i=R\cos T$. We may conjugate all the transforms to make $B\ge0$. Put $k=0.0778$ and $C=1+k$. For a bounded $C^1$ function $W(X,q)$ define
\[
 P=k+(1-2q)W+2q(1-q)W_q,\qquad d=q W_X .
\]
The inequality verified in this paper is
\begin{equation}\label{target}
 \boxed{P+dU+f_n(A,B)-CR\cos T\ge0.}
\end{equation}
Indeed $tX'=qU$ and $tq'=2q(1-q)$ give
\[
 P+dU-k=(1+t^2)\frac{\mathrm d}{\mathrm dt}
 \left[\frac{tW(X(t),q(t))}{1+t^2}\right].
\]
The bracket vanishes at both ends. Integrating \eqref{target} using \eqref{tv} now gives $CD-\lab\ge0$. No folded angle is differentiated.

Following the many-source construction in \cite{code}, take
\[
 W=-\beta(1-R)+w_0(X)+q w_1(X)+q(1-q)w_3(X).
\]
The $w$ are cubic Hermite interpolants on $[0,4.5]$, extended by $(0,v,0)$ with zero derivatives beyond $4.5$. The files in the directory \texttt{all} of \cite{code} give exact decimal values and derivatives, in columns indexed by $0,1,2,3$ with column $2$ unused.
\begin{center}
\begin{tabular}{cccc}
\toprule
$n$ & $\beta$ & $v$ & Data file\\
\midrule
4 & .064 & .041 & \texttt{params4.h}\\
5 & .064 & .0413 & \texttt{params5.h}\\
6,7 & .064 & .037 & \texttt{params6.h}\\
8 through 15 & .055 & .037 & \texttt{params8.h}\\
16 and above & .054 & .040 & \texttt{params0.h}\\
\bottomrule
\end{tabular}
\end{center}
The coefficients arose from numerical linear optimization and searches for violations, followed by adjustments near the last knots. The proof uses only their final values. We first explain the middle range $1/16\le X\le4.5$.

\section{Separating the sources}
Fix $X,q$ for the moment. Enclose $(A,B)$ in a rectangle $E$ and $T$ in an interval $I$. For any three real slopes $a,b,c$ use
\[
 f_n(A,B)-CR\cos T\ \ge\
 \min_E(f_n-aA-bB)+\min_I(-CR\cos T-cT)
 +aA+bB+cT .
\]
The first minimum concerns two real variables. The second concerns one. All the remaining source dependence is additive. For a single source put
\[
 y=a(1-\e^{-x}\cos t_i)+b\e^{-x}\sin t_i+c t_i+d u_i .
\]
For a common slope $\lambda$, suppose $y\ge\lambda x+\gamma$ on a region containing every source. Then $\sum_i y_i\ge\lambda X+n\gamma$. If $\gamma=0$ the bound works at every length.

\paragraph{One exceptional source.}
For a threshold $\rho\le1/2$, either all $x_i\le\rho X$ or a largest source has attenuation $H_*\ge\rho X$. In the latter case distinguish its sign and confine $H_*$ to a subinterval $[l,h]$. Every other attenuation is at most
\[
 \min(h,X-l,X/2).
\]
The last inequality holds since two entries cannot exceed half the sum. Let $r=1$ when a source is distinguished and $r=0$ otherwise. If the distinguished source has intercept $\gamma_*$ and ordinary sources have intercept $\gamma$, we obtain the lower bound
\begin{equation}\label{dual}
 P+\min_E(f_n-aA-bB)+\min_I(-CR\cos T-cT)
 +\lambda X+(n-r)\gamma+r\gamma_* .
\end{equation}
For $n\ge16$ take $\gamma=0$ by minimizing $y/x$ on ordinary sources with $x>0$. The origin contributes zero. At finite counts the program proposes $\lambda$ from lower convex hulls of planar points $(x,y)$. It then checks both intercepts directly. The hull computation and the choice of slopes need no accuracy guarantee.

The certificate takes $\rho=11/32$ for $4\le n\le7$ on spline segments numbered $7$ through $15$ starting at zero. Elsewhere it uses $1/2$. The case distinction covers every list even when several entries tie. The slopes may vary between rectangles, intervals and subdivisions. This freedom is what permits a finite verification with no enumeration of the $n$ phases.

\section{The harmonic minimum}
For fixed $n$, $f_n-aA-bB$ is harmonic. Its minimum on $E$ is on the boundary. The grid has spacing $\delta=1/32$ in both coordinates. Along each edge evaluate its nodes and subtract $\delta^2/8$ times a bound for the absolute second derivative. This interpolation rule follows by comparison with the quadratic of constant second derivative and zero endpoint values. For finite $n$ a sufficient bound is
\[
 \max_E\left|1+(-A+\ii B)/n\right|^{n-2},
\]
found at a corner. Rectangles are contained in $[0,8]\times[0,5]$.

\paragraph{Every $n\ge16$ at once.}
Set $w=A-\ii B$, $s=1/n$ and $F_s=\exp(g(s))$, where
\[
 g(s)=\log(1-sw)/s=-w\int_0^1\frac{\dd t}{1-swt}.
\]
Use the continuous value at zero. For $0\le s\le1/16$ the logarithm is analytic in $w$ throughout the rectangle. Put $\mu=1-A/16$ and $M=\exp(-A+|w|^2/32)$. The inequality $\log(1+y)\le y$ gives $|F_s|\le M$. Differentiation under the integral gives
\[
 |g'|\le |w|^2/(2\mu^2),\qquad
 |g''|\le 2|w|^3/(3\mu^3),\qquad
 |\partial_s^2F_s|\le M\left(\frac{|w|^4}{4\mu^4}+
                                      \frac{2|w|^3}{3\mu^3}\right).
\]
At each grid node use the minimum over $s=0$ and the reciprocals of
\[
 128,\ 64,\ 48,\ 40,\ 32,\ 28,\ 24,\ 22,\ 20,\ 18,\ 17,\ 16 .
\]
The maximum gap is $1/128$. Subtract the last derivative bound divided by $8\cdot128^2$. This gives a lower bound for the entire continuum. For spatial interpolation the second derivative is bounded by $M/\mu^2$. The program maximizes $M$ using the smallest $A$ and largest $|B|$ and minimizes $\mu$ using the largest $A$.

Thus a single table supplies the first minimum in \eqref{dual} for the unbounded range of counts. Harmonicity is applied at each fixed $s$ before taking the uniform lower bound. For the second minimum in \eqref{dual} the same interpolation rule uses a mesh of width at most $1/24$ and second derivative bound $CR$.

\section{A finite enclosure for each source}
Fix a $q$ interval with upper endpoint $q_+$. Write $\alpha=|t_i|$ and $z=\e^{-x+\ii\alpha}$. The desired region lies under $\alpha=\min(\pi,G_{q_+}(x))$. We describe how \texttt{grid.h} encloses it by a finite set of points with errors. Either sign of the imaginary part may be used.

Choose radial knots $x_i$ covering the specified attenuation interval, with heights $h_i$ enclosing the phase from above. Until the first crossing of $\pi$, use upper bounds on $G_{q_+}$. At a crossing keep the upper bound even if it slightly exceeds $\pi$. After the crossing take heights at least $\pi$. Convexity of $G_{q_+}$ shows that the broken line is an upper bound, including the crossing segment. If the first height is already at least $\pi$, a constant bound suffices.

Over $[l,h]$ with endpoint heights $d,e$, write $\alpha$ as a fraction $\xi\in[0,1]$ of the linearly interpolated height. First interpolate between $(l,\xi d)$ and $(h,\xi e)$. The absolute error for the complex transform is bounded by
\[
 \frac{\e^{-l}}8\big((h-l)^2+(e-d)^2\big)
\]
by the second derivative along the segment. Allocate this error proportionally to $x$ by dividing the bound by $l$ and multiplying by the radial coordinate at each vertex. For $l=0$, use the interpolation factor $\tau(1-\tau)/2\le x/(2h)$ with $\tau=x/h$, giving the error per unit $x$ of $(h^2+e^2)/(2h)$. Take the larger allowance from adjacent segments. The origin is exact.

At the knot $x_i$ interpolate the angle on an equally spaced mesh from $0$ to $h_i$ with $K_i$ intervals. Add $\e^{-x_i}(h_i/K_i)^2/8$ to the error at each vertex. This gives convex weights reproducing $x,\alpha$ and enclosing $z$ by the weighted sum of the vertex disks. Consequently if the disk radius is $\epsilon$, subtract $\sqrt{a^2+b^2}\epsilon$ in the check of $y$. No angular error is needed for the linear term $c t_i$.

The lower velocity bound is interpolated from $j(x_i)$ by concavity. The upper bound $2x_i$ interpolates exactly. The following refinement tightens the latter when the phase is large.

\section{Using the phase to bound the velocity}
At angular vertex $j$ of knot $i$, let $l_i,r_i$ be the neighboring radial knots, including the knot itself at a missing end. A point using the vertex with positive weight must have
\[
 x\le r_i,\qquad \alpha\ge
 \frac{(j-1)_+}{K_i}\min(h_{i-1},h_i,h_{i+1})
\]
with missing heights omitted. This follows by first recovering $\xi$ from the angular interpolation. The code may weaken the lower bound to zero.

At a vertex choose $p_{ij}\in[0,l_i]$ with $\Phi(r_i,p_{ij},q_+)$ strictly below this angular lower bound, or take zero. The test uses an upper enclosure of $\Phi$. Monotonicity in all three arguments gives $p_{ij}\le p^*$ for any actual scalar source using the vertex. Assign the upper velocity $L(x_i,p_{ij})$ there.

\begin{lemma}
The weighted sum of the assigned upper velocities bounds the true velocity from above.
\end{lemma}
\begin{proof}
On one radial segment let $p_0$ be the largest of the $p_{ij}$ used with positive weight, assigning zero at the origin. All of them are at most the left endpoint by construction. Hence at each vertex $L(x_i,p_{ij})\ge L(x_i,p_0)$. For fixed $p_0$ the latter is affine in $x_i$. Interpolation gives $L(x,p_0)\ge L(x,p^*)$, as required.
\end{proof}
For $d\ge0$ one uses the lower velocity and for $d<0$ the upper. Only the case $n=4$ uses the refinement.

\paragraph{Initial aggregate bounds.}
The inequality $1-\Re z_i\ge1-\e^{-x_i}$ gives $A\ge1-R$. For upper bounds on $A,B,|T|$ multiply the upper endpoint of $X$ by the largest vertex ratios
\[
 (1-\Re z_i+\epsilon)/x_i,\quad
 (|\Im z_i|+\epsilon)/x_i,\quad \alpha_i/x_i
\]
away from the origin in either region. Round the first two aggregate intervals outward to the spatial grid. Some rectangles are also excluded by the global bounds proved in Section~11.

\section{Interpolation in the two remaining variables}
On a $q$ interval the feasible regions above use only its upper endpoint. With $X,U$ fixed, $P+dU$ is cubic in $q$. It suffices to check the four Bernstein coefficients of \eqref{target}. For coefficient $i$ form the triple consisting of $i$ upper endpoints and $3-i$ lower endpoints. Let $a_1,a_2,a_3$ be the mean, the average of the three pairwise products, and the product. These are the Bernstein coefficients of $q,q^2,q^3$. With $w=(w_0,w_1,w_3)$, replace $P,d$ by
\begin{align*}
 P_i&=k-\beta(1-2a_1)(1-R)+F\cdot w,\\
 d_i&=-\beta a_1R+G\cdot w',\\
 F&=(1-2a_1,3a_1-4a_2,3a_1-9a_2+6a_3),\\
 G&=(a_1,a_2,a_2-a_3).
\end{align*}
The constant terms in $q$ are unchanged. Each coefficient may have its own separating slopes.

Take $X\in[L,H']$ in a single spline piece, with $\Delta=H'-L$. Interpolate $P_i+d_iU-CR\cos T$ linearly between the endpoints, holding $U,T$ fixed. Subtract
\[
 \frac{\Delta^2}{8}
 \left(\sup|P_i''|+2H'\sup|d_i''|+C\e^{-L}\right).
\]
The code bounds each derivative term by term, using endpoint maxima for the absolute values of affine second derivatives of cubics.

For a fixed triple $a,b,c$, let the two bounds \eqref{dual} at the endpoints be $b_L,b_H$ with attenuation slopes $\lambda_L,\lambda_H$. In applying these bounds the true sum of the individual attenuations is still $X$. Thus before the interpolation error the lower bound is
\[
 (1-\tau)b_L+\tau b_H+\tau(1-\tau)\Delta(\lambda_L-\lambda_H),
 \qquad \tau=(X-L)/\Delta .
\]
It suffices to take the smaller endpoint bound and subtract $\Delta(\lambda_H-\lambda_L)_+/4$. For the infinite range the verifier subtracts $\Delta|\lambda_H-\lambda_L|/4$. This accounts for the dependence of the supporting line on the interpolation endpoint.

\section{Small total attenuation}
Suppose $0<X\le1/16$. Since $(\e^{4v}-1)/v$ is increasing, for $0\le x\le X$ we have
\[
 G_q(x)\le\tfrac23\sqrt{16(\e^{1/4}-1)q}\ x^{3/2},
 \qquad G_q(x)^2\le2.04\,q x^3 .
\]
In particular $T^2\le2.04 X^3$. Let $Y,S$ be the total attenuation and signed phase of a word of $n$ independently selected uniform indices. Then $\mathbb E Y=X$, $\mathbb E S=T$ and
\[
 \mathbb E S^2=T^2+\sum_i t_i^2-T^2/n.
\]
Jensen's inequality and $1-\cos S\le S^2/2$ give
\[
 f_n=\mathbb E(\e^{-Y}\cos S)\ge R-T^2/2-1.02qX^3 .
\]
Also $CR(1-\cos T)\ge T^2/2$, since $C\e^{-1/16}(1-2.04/(12\cdot16^3))>1$.

The part of $P+dU$ from $k$ and the exponential term in $W$ is
\[
 k-\beta(1-R)+q\beta\{2(1-R)-RU\}\ge k-\beta(1-R)
\]
by $U\le2X$ and $XR\le1-R$. Thus after division by $X$ a lower bound for \eqref{target} is
\[
 (k-\beta)(1-X/2)-1.02qX^2+
 F\cdot(w/X)+(U/X)G\cdot w' ,
\]
where $F,G$ are as above with $a_i=q^i$. Here $2-4X\le U/X\le2$ by \eqref{region} and $j(x)\ge2x-4x^2$. Each first spline piece has zero value and derivative at the origin, so $w/X$ is polynomial. The program \texttt{small.cpp} checks both endpoint choices of $U/X$ on $128$ equal intervals in each of $X,q$ by ball arithmetic. All five sets of coefficients give a lower bound exceeding $0.0013$. At $X=0$ there is equality in \eqref{target}.

\section{Large total attenuation and global bounds}
For $X\ge4.5$ we have $R\le0.01111$ and $2XR\le9\cdot0.01111$. Thus $P+dU-CR\cos T$ is at least
\[
 L(q)=k-\beta(1-2q)h+vq(3-4q)-0.01111(C+9\beta q),
\]
where $h=1$ up to $1/2$ and $h=0.98889$ thereafter. Use $32$ equal subintervals in $q$ and let $L_*$ be the smaller endpoint value on each. Concavity on each interval gives $L\ge L_*>0.0018$.

For each such interval \texttt{ends.cpp} uses the one-source enclosure of Section~7 on $0\le x\le3$ to obtain bounds valid at every attenuation,
\[
 \Re z\ge r_0>-.37,\quad |\Im z|\le b_0<.481,\quad
 |\Im z|\le\lambda(1-\Re z),\quad |\Im z|-.4\Re z\le.49 .
\]
For the ratio bound divide the upper imaginary magnitude by the lower real deficit at each nonzero vertex. For $x\ge3$ the disk of radius $\e^{-3}$ suffices, since the program allows at least $.05$ in both coordinates and $\lambda\ge.055$. The largest $\lambda$ used is less than $.731$. All these half-plane bounds pass to $m$. They also justify the extra exclusions in the middle range.

\paragraph{Four through fifteen.}
At least one $x_i\ge4.5/n$. Hence, writing $m=r+\ii y$ with $y\ge0$,
\[
 y+\lambda r\le\min\left(\lambda,
 \frac{(n-1)\lambda+\e^{-4.5/n}\sqrt{1+\lambda^2}}{n}\right).
\]
Starting with $[r_0,1]\times[0,b_0]$, discard boxes excluded by this inequality or $y-.4r\le.49$. On each remaining box let $m_0$ be the center, $h_0$ the half diagonal and $M_0$ the largest modulus. Subdivide until
\[
 \Re m_0^n-nh_0 M_0^{n-1}>-L_* .
\]
This test follows by integration along line segments. The reference run visited $12{,}444$ boxes.

\paragraph{Sixteen or more.}
If $|m|\le.65$ then $|m|^n<.0018$. Otherwise the preceding coordinate bounds force $r>0$. Write $m=\rho\e^{\ii\theta}$, $0\le\theta<.84$, using $\sin\theta\le.481/.65$. Put $\phi=\arctan\lambda$. Then $\theta+\phi<\pi/2$ and
\[
 \rho\le\frac{\sin\phi}{\sin(\phi+\theta)} .
\]
If $\cos(n\theta)<0$, take $u=\min(n\theta,\pi)$. By concavity and monotonicity of $\log\sin$ on $(0,\pi/2]$,
\[
 n\log\frac{\sin(\phi+\theta)}{\sin\phi}
 \ge16\log\frac{\sin(\phi+u/16)}{\sin\phi}.
\]
Indeed first decrease $\theta$ to $u/n$, then compare the secant slopes. Consequently
\[
 -\Re m^n\le
 \frac{-\cos u}{\big(\cos(u/16)+\sin(u/16)/\lambda\big)^{16}} .
\]
The denominator is increasing on $[\pi/2,\pi]$. On the intervals $[j/32,(j+1)/32]$ for $50\le j\le100$, intersected with this range, use the left endpoint for the denominator and the right endpoint for the numerator, replacing the final numerator by one. The verifier checks that every upper bound is below $L_*$. This completes the large-$X$ estimate.

\paragraph{Completion and singular laws.}
The middle verification and the two endpoint estimates prove \eqref{target} for $n\ge4$. Together with Appendix~\ref{three} and the two-source argument this covers all lengths. Integration proves the comparison for positive definite Gaussian laws. For arbitrary covariances add independent $N(0,\epsilon I)$ noise to each observation. The three distances converge to their original values as $\epsilon\downarrow0$. Indeed convolution contracts TV, and the reverse limit inequality follows by weak convergence tested against continuous functions valued in $[0,1]$, which recover TV by regularity. Labels pass through unchanged. This proves the bounds in Theorem~\ref{all}.

For $n=2$ the bound is strict at positive distance for nonsingular laws by Appendix~\ref{two}. If a pair contains a point mass then either $D=1$ or that pair is identical. In the latter case the other pair has $F\le2D$ by the triangle inequality, so $\lab\le D$. Thus neither infimum is attained. The exact constants for fixed $n\ge3$ and the vector comparison for $2\le n\le4$ remain open here.

\section{Verification details}
The code distinguishes the search for separating slopes from their verification. In \texttt{verify.cpp}, an ellipsoid iteration proposes $(a,b,c)$. For fixed counts the lower hull proposes $\lambda$ at each $X$ endpoint. The routine \texttt{support} checks each proposal on all vertices, choosing the worse sign on ordinary sources. In the unlimited case \texttt{oracle} uses the minimum per unit attenuation. If no proposal proves the inequality, the code bisects. Every successful branch covers its full input region. The driver requires success on all subdivisions.

\paragraph{Coverage.}
There are sixteen spline segments. For each we use the ordinary case and the two possible signs of a distinguished source. The initial $q$ intervals are the four quarters of $[0,1]$. The Python driver checks coverage including each length from $4$ to $15$ and a separate index $0$ for all larger lengths. In a recursive split the code may omit a Bernstein coefficient only when it has already been proved on the parent. Endpoints of a bisected interval belong to both children. The reference run grouped $13\cdot16\cdot3\cdot4=2496$ initial cases into $750$ jobs. It visited $120{,}460$ outer boxes and $810{,}800$ inner boxes, including internal nodes.

\paragraph{Elementary functions.}
The header \texttt{rigor.h} uses binary64 arithmetic with rounding to nearest, correctly rounded square root, and no contraction or fast math. It represents a real number by a center and an absolute error. For product centers $a,b$ and radii $r,s$, use radius $|a|s+r(|b|+s)$. For $a>2r$ the reciprocal uses $2r/a^2$. For $a>r$ the square root uses $r/\sqrt a$, and otherwise the enclosure starts from zero. Radius calculations add $2\cdot10^{-15}(|a_{\rm out}|+r_{\rm out}+10^{-25})$. This covers rounding of the center and fewer than ten successive operations on nonnegative radii with unit roundoff $2^{-53}$. Endpoints use an additional $2\cdot10^{-15}(1+|a|+r)$. Exact decimal inputs are enclosed on conversion.

For $\e^x-1$ reduce by $64$, check the reduced magnitude is at most $.29$, use degree $16$ with error $10^{-20}$ and double six times by $y\mapsto y(2+y)$. Sine and cosine use degrees $35$ and $34$ on $[-3.142,3.142]$ with error $10^{-22}$. The bounds follow from Taylor's theorem and the alternating tails.

\paragraph{The phase integral.}
With $c=\sqrt{1-q}$ and $v=\sqrt{\e^{4p}-1}$, differentiation gives
\[
 G_q(p)=\tfrac12\left(\sqrt q\,\frac{\operatorname{arsinh}(cv)}{c}
                        -\arctan r_q(p)\right)
\]
with the continuous interpretation at $c=0$. Starting at $w=v$, six applications of
$w\mapsto w/\sqrt{2(1+\sqrt{1+c^2w^2})}$ reduce the hyperbolic angle. With $z=w/\sqrt{1+c^2w^2}$ the quotient above is $64\operatorname{arctanh}(cz)/c$. Three circular half-angle steps reduce the arctangent. After factoring out the linear arguments, each series is evaluated through degree $12$ in the squared argument, checked to be at most $.041$. The error is below $.041^{13}/(27(1-.041))<10^{-17}$.

\paragraph{Final linear tests.}
The program encloses each transform and $j$ with combined numerical radius less than $10^{-9}x$, included in the vertex allowance. The angular mesh allows $10^{-14}$ for rounding the angular coordinate in the transform. The computed $P_i,d_i,CR$ have combined error below $10^{-9}$ at an endpoint, costing at most $10^{-8}$ since $U\le9$. A final $10^{-7}$ is subtracted in each linear test. To see the remaining margin, the sum of absolute separating slopes is below $100$, $|d_i|<10$ and finite-count attenuation slopes lie in $[-5,5]$. The vertex terms have absolute sum below $1000$. In the unlimited case after division by $x$ use $|1-z|/x\le1+|t_i|/x$, $|t_i|/x\le16$, $u/x\le2$. Indeed $G_1(x)/x$ is increasing up to $x=1/4$, and beyond this point use the angular cap, including its $0.0001$ overhang. The same bounds with slack cover the grid errors. Even allowing $10^5$ for the sum of absolute contributions to the final test and $100$ rounded operations along each path gives less than $2\cdot10^{-9}$ in roundoff. Minima select a term and do not accumulate errors over the mesh. Arc interpolation includes an additional $10^{-12}$ in its cosine allowance. Ordinary library transcendental functions only propose mesh widths, lower phase parameters or separating slopes.

\paragraph{Reproduction.}
The fixed revision in \cite{code} contains the exact spline tables, source files and transcripts. From its Gaussian directory run
\begin{verbatim}
python3 all/check.py -j 8
python3 three/check.py -j 8
\end{verbatim}
Use Python 3 and a C++17 compiler with the arithmetic assumptions above. Each driver builds the executables in a temporary directory and checks the initial covering. Check the final success line and the exit status. The choice of slopes and work counts may vary. Both runs are needed. Neither relies on the numerical optimization used to find the splines.

\paragraph{Cross-checks.}
The supplementary directory \texttt{anc} contains the spline data as decimals, run transcripts, and a Python check. Running \texttt{python3 anc/check.py} verifies the endpoint conditions and the initial partitions recorded in the transcripts. It also gives a separate proof of the small-$X$ polynomial bounds of Section~10. Substitute $U/X=2$ or $2-4X$ and expand in $16X$ and $q$ on the unit square. Both degrees are at most three. Replace each power $z^i$ by its degree-three Bernstein coefficients $\binom ai/\binom3i$ for $0\le a\le3$, taking zero for $a<i$. Bisect by averaging adjacent coefficients in alternating coordinates until all coefficients exceed $0.0013$. The calculation uses exact rational arithmetic.

The full verifiers were also run with a separately implemented arithmetic layer \cite{audit}. It evaluates the exponential after division by 32, uses a quarter-angle sine expansion, and computes the inverse hyperbolic sine by its binomial series after seven halvings. This checks the numerical enclosures while sharing the geometric inequalities and subdivision code. The transcripts alone do not verify those inequalities. The proof relies on the full verifiers in \cite{code}.

\appendix
\section{The analytic comparison for two sources}\label{two}
We give the two inequalities used in Section~2. Throughout this appendix the second argument of $\N$ is the variance. Write $F_i,G_i$ for the two distances defined there. The first inequality is the one-dimensional energy distance identity \cite{energyref} applied to scores.
\begin{lemma}\label{energy}
For any two pairs of probability measures, $G_1+G_2\le 2D$.
\end{lemma}
\begin{proof}
For each pair let $X_i=\mathrm d(P_i-Q_i)/\mathrm d(P_i+Q_i)$ under the law $(P_i+Q_i)/2$. Use independent $X_1,X_2$ and independent copies $X_i'$. Expanding the product densities $1\pm X_i$ gives $D=\E|X_1+X_2|$ and $G_i=\E|X_i-X_i'|$. If $U=X_1$ and $V=-X_2$ have distribution functions $A,B$, integration of the indicators separating two points at level $t$ gives
\[
 2D-G_1-G_2=2\int_{\mathbb R}(A(t)-B(t))^2\dd t\ge0 .
\]
\end{proof}

\begin{lemma}\label{gauss}
For two univariate normal laws with positive variances, $F\le(\pi/\e)G$, strictly unless the laws coincide.
\end{lemma}
\subsection{The Gaussian comparison}
If the variances agree, reflection about the midpoint of the means interchanges $P,Q$, so $F=G$. Otherwise, swap the hypotheses if necessary and apply a common affine change of variable to write
\[
 P=\N\left(\frac{a}{1-r},\frac1{1-r}\right),\qquad
 Q=\N\left(\frac{a}{1+r},\frac1{1+r}\right),\qquad 0<r<1,\quad a\ge0 .
\]
Indeed, scale the precisions to sum to two, translate to equalize the two means times their respective precisions, and reflect if necessary. Put
\[
 s=\operatorname{arctanh}r,\quad b=\frac{a^2}{1-r^2},\quad h=\frac{s}{r}+b,\quad u=(1-r^2)b.
\]
The log likelihood ratio at $x$ is $r(x^2-h)$. In particular $F$ is the excess probability under $P^{\otimes2}$ over $Q^{\otimes2}$ outside the circle of radius $\sqrt{2h}$.

For independent $X\sim P,Y\sim Q$ we have $G=\E\operatorname{sign}((X-Y)(X+Y))$ by interchanging $X,Y$. Divide $X-Y,X+Y$ by their common standard deviation $\sqrt{2/(1-r^2)}$. The resulting normals have means $r\sqrt{2b},\sqrt{2b}$, unit variances and correlation $r$. Conditioning on the second gives, with $Z$ standard normal,
\begin{equation}\label{G}
 G=\E\left[2\Phi\bigl(\sinh(s)|Z+\sqrt{2b}|\bigr)-1\right],
\end{equation}
where $\Phi$ is the standard normal distribution function.

\paragraph{Concentric laws.}
When $b=0$, exponential radial tails for $F$ and the angle between the two sign half-planes for $G$ give
\begin{equation}\label{base}
 F_0=2\sinh(s)\exp(-s\coth s),\qquad
 G_0=\frac2\pi\arctan(\sinh s).
\end{equation}
Indeed the radial tails are $\exp(-(1\mp r)s/r)$, and the two centered unit normal projections with correlation $r$ have opposite signs with probability $\arccos(r)/\pi$ by rotational symmetry.

The ratio $F_0/G_0$ tends to $\pi/\e$ as $s\downarrow0$. In fact with $v=s\coth s>1$ we have
\[
 F_0'(s)=\frac{2s}{\sinh s}\e^{-v},\qquad G_0'(s)=\frac{2}{\pi\cosh s},
 \qquad \frac{F_0'(s)}{G_0'(s)}=\pi v\e^{-v}<\frac{\pi}{\e}.
\]
Since both distances vanish at zero, $F_0<(\pi/\e)G_0$ for every $s>0$.

\paragraph{Displacing the means.}
Fix $r$ and differentiate with respect to $b>0$. We will show that $F_b\le(\pi/\e)G_b$. From \eqref{G}, differentiation under the integral and completion of the square yield
\begin{equation}\label{Gder}
 G_b=\frac{r\,\e^{-r^2b}}{\sqrt{\pi b}}\erf(\sqrt u),\qquad
 \erf(x)=\frac2{\sqrt\pi}\int_0^x\e^{-t^2}\dd t .
\end{equation}
Indeed with $m=\sqrt{2b}$, $\lambda=\sinh s$ and $\varphi=\Phi'$, the derivative in $m$ is $2\lambda\int\operatorname{sign}(v)\varphi(\lambda v)\varphi(v-m)\dd v$. The normalized product density is Gaussian with mean $m/(1+\lambda^2)$ and variance $1/(1+\lambda^2)$.

For $F$ the moving boundary contributes zero because the densities agree there. Differentiating a translated Gaussian in $a$ gives the negative spatial derivative in the direction of its mean velocity. Integration over the exterior therefore gives the outward flux across the circle, with the normal directed away from its center. At angle $\theta$ measured from the diagonal $(1,1)$, the common density is
\[
 \frac{\sqrt{1-r^2}}{2\pi}\exp\bigl(-h-b+2\sqrt{uh}\cos\theta\bigr).
\]
The difference of the two mean velocities in $a$ has normal component $2\sqrt2\,r\cos\theta/(1-r^2)$. Multiplying by the line element $\sqrt{2h}\dd\theta$ and $\mathrm da/\mathrm db=\sqrt{1-r^2}/(2\sqrt b)$ gives
\begin{equation}\label{Fder}
 F_b=2r\sqrt{h/b}\,\e^{-h-b}I_1(2\sqrt{uh}),\qquad
 I_1(x)=\frac1{2\pi}\int_0^{2\pi}\e^{x\cos\theta}\cos\theta\dd\theta .
\end{equation}
All differentiations on compact subintervals of $b>0$ admit polynomial times Gaussian majorants. Expanding the exponential in the circle integral gives
\[
 I_1(2\sqrt v)=\sqrt v\,A(v),\qquad
 A(v)=\sum_{k\ge0}\frac{v^k}{k!(k+1)!}.
\]
Consequently
\begin{equation}\label{ratio}
 \frac{F_b}{G_b}=\pi\,\frac{h\e^{-h-u} A(uh)}{\int_0^1\e^{-ut^2}\dd t}.
\end{equation}

\subsection{The power series inequality}
We claim that for $u\ge0$ and $h\ge1+u$,
\begin{equation}\label{scalar}
 h\e^{-h-u} A(uh)\ \le\ \e^{-1}\int_0^1\e^{-ut^2}\dd t .
\end{equation}
Give $K$ the probabilities proportional to $(uh)^k/(k!(k+1)!)$. Shifting the series gives $\E[K(K+1)]=uh$. Hence $(\E K)(\E K+1)\le uh\le h(h-1)$ by Jensen. The logarithmic derivative of the left side in $h$ is $(1+\E K)/h-1\le0$. It suffices to prove
\[
 (1+u)A(u(1+u))\le\int_0^1\e^{(2-t^2)u}\dd t .
\]
We compare coefficients of $u^n/n!$. They are, respectively,
\[
 a_n=\sum_{\substack{0\le k\le n\\2k+1\ge n}}
 \frac{\binom nk}{(2k+1-n)!},\qquad b_n=\int_0^1(2-t^2)^n\dd t .
\]
Let $M_n=\binom n{\lfloor n/2\rfloor}$. By parity of the factorial index, $a_n/M_n$ is at most $\sinh 1$ for even $n$ and $\cosh 1$ for odd $n$. To bound $b_n$ from below, the arithmetic-geometric mean inequality gives
\[
 2-t^2=1+(1-t^2)\ge2\sqrt{1-t^2}.
\]
Consequently, with $t=\sin\theta$,
\[
 \frac{b_n}{M_n}\ge C_n:=
 \frac{2^n}{M_n}\int_0^{\pi/2}\cos^{n+1}\theta\dd\theta .
\]
The Wallis integral recurrence, obtained by integration by parts, gives
\[
 \frac{C_n}{C_{n-2}}=\frac{4n}{n+1}\frac{M_{n-2}}{M_n}
 =\begin{cases}
 n^2/(n^2-1),& n\text{ even},\\
 1,& n\text{ odd}
 \end{cases}
 \qquad(n\ge2).
\]
Thus for every odd $n$, $C_n=C_1=\pi/2>\cosh 1$. For every positive even $n$, $C_n\ge C_2=4/3>\sinh 1$. The numerical comparisons follow at once from the exponential series and $\pi>3.1$. Hence $b_n>a_n$ for $n\ge1$, while $b_0=a_0=1$. This proves \eqref{scalar}.

Since $s/r>1$ and $b\ge u$, \eqref{ratio} now implies the desired derivative inequality. Integrating from zero by continuity and using the strict concentric comparison proves Lemma~\ref{gauss}.

\section{The three-source certificate}\label{three}
For $n=3$ and positive variances we prove $\lab\le1.0778D$. Use the notation of Sections 2--4. In this appendix the files refer to the \texttt{three} directory of \cite{code}. The scalar variance parameter is denoted by $p$ as in Section~3. We retain its constraint on the velocity and add a dependence on the individual attenuations to the integral correction.
\subsection{The phase constraint and the integral correction}
\begin{lemma}\label{phase}
Write $z=\e^{-x+\ii\epsilon\alpha}$ with $\alpha\in[0,\pi]$ and $\epsilon\in\{-1,1\}$. Suppose $x\le x_+$, $q\le q_+$, $\alpha\ge\alpha_-$. Then
\[
 \alpha\le \Phi(x_+,x_+,q_+).
\]
If $0\le a\le x_+$ and $\Phi(x_+,a,q_+)<\alpha_-$, then $p\ge a$. For any such $a$, or simply $a=0$, we have
\begin{equation}\label{range}
 j(x):=\tfrac12(1-\e^{-4x})\le L(x,p)\le L(x,a).
\end{equation}
\end{lemma}
\begin{proof}
The folded angle satisfies $\alpha\le |\theta|$ regardless of winding. The function $\Phi$ increases in $x$ and $q$ and has $p$ derivative $(x-p)r_q'(p)\ge0$ in the interior. This proves both claims about phase. Since $\partial_p L=-8(x-p)\e^{-4p}$, the bounds follow.
\end{proof}
This lets us work on a compact angle interval. Once $a$ is fixed, the upper bound in \eqref{range} is affine in $x$. In particular a large angle can preclude a large value of $L$.

Put $u_i=L(x_i,p_i)$, $U=\sum u_i$, $J=\sum j(x_i)$ and $V=2\sum \e^{-4x_i}u_i$. Thus $tX'=qU$, $tJ'=qV$. Set $k=0.0778$, $C=1+k$, $\beta=0.06681540954$ and
\[
 W=-\beta(1-R)+w_0(X)+q w_1(X)+qJ w_2(X)+q(1-q)w_3(X).
\]
The four functions $w_i$ are cubic Hermite interpolants. The companion file \texttt{params.h} specifies the knots and the four pairs of values and derivatives at each knot as exact decimals. Above $4.5$ use $(0,0.064,0,0)$, agreeing to first order. Define
\[
 \cB=k+(1-2q)W+2q(1-q)W_q+q U W_X+q V W_J .
\]
Our certificate proves
\begin{equation}\label{goal}
 \cB+\Re m^3-C R\cos T\ge0,\qquad T=\sum_i\epsilon_i\alpha_i .
\end{equation}
Indeed $\cB-k=(1+t^2)\frac{\mathrm d}{\mathrm dt}[tW/(1+t^2)]$. The bracket vanishes at both endpoints since $W$ is bounded. Thus integrating \eqref{goal} gives $C D-\lab\ge0$ by \eqref{tv}. The signs of the folded angles need not be continuous. Only $X,J,q$ are differentiated.

\subsection{The ends of the attenuation range}
\paragraph{Small $X$.}
For $0\le X\le 2^{-17}$ the first Hermite pieces have zero constant and linear coefficients, quadratic coefficients below $2$ in modulus and cubic coefficients below $10$ in modulus. These checks are in \texttt{setup}. Thus $|w_i|\le3X^2$ and $|w_i'|\le5X$. Since $J,U\le2X$ and $V\le4X$, the total contribution of these four functions to $\cB$ has modulus at most $100X^2$, by direct substitution. The contribution including $k$ from the other terms is
\[
 k-\beta(1-R)+q\beta\{2(1-R)-RU\}\ge k-\beta(1-R)
\]
since $XR\le1-R$. Here $r_q(v)\le3\sqrt v$ for $0\le v\le X$, so $|\theta_i|\le 2x_i^{3/2}$. Expand $m^3$ as the average over $27$ words. Their mean attenuation is $X$, and every absolute phase is at most $6X^{3/2}$. The inequalities $\e^{-u}\ge1-u$ and $1-\cos v\le v^2/2$ yield $\Re m^3\ge1-X-18X^3$. The left side of \eqref{goal} is at least
\[
 (C-\beta)(1-R)-X-100X^2-18X^3\ge0
\]
by $1-R\ge X-X^2/2$.

\paragraph{Large $X$.}
For $X\ge4.5$, using $R\le0.01111$ and $2XR\le9\cdot0.01111$ gives
\[
 \cB-CR\cos T\ge k-\beta(1-2q)h+0.064q(3-4q)
 -0.01111(C+9\beta q)=:A(q),
\]
with $h=1$ for $q\le1/2$, $h=0.98889$ otherwise. For $q\le0.006$ we have $A(q)>-0.001$ and $|\theta_i|\le tx_i\le0.078x_i$. If $X\le5$, all angles have modulus at most $0.39$. Hence $\Re m^3\ge R\cos^3(0.39)\cos(1.17)>0.001$. If $X\ge5$, replace $0.01111$ in the last term by $0.00674$ and $9$ by $10$, obtaining a bound above $0.003$. Also $|\Im m|\le0.078/\e$ and $\Re m\ge-\exp(-\pi/0.156)$ since a negative real part requires $x_i\ge\pi/0.156$. Thus $\Re m^3>-0.001$ by minimizing $a^3-3ab^2$ in $a\ge0$ and treating $a<0$ separately.

On the four remaining intervals, concavity on either side of $1/2$ gives the lower bounds below for $A$. The file \texttt{tail.cpp} checks $\Re m^3$ strictly exceeds the negative of each stated bound.
\begin{center}
\begin{tabular}{lrr}
\toprule
$q$ & Lower bound for $A$ & Boxes visited\\
\midrule
$[0.006,0.04]$ & $0.00089$ & 1,081\\
$[0.04,0.2]$ & $0.011$ & 1,339\\
$[0.2,0.45]$ & $0.05$ & 1,723\\
$[0.45,1]$ & $0.061$ & 18,287\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The finite verification}
Sort $x_1\ge x_2\ge x_3$. For the preceding tail check replace each $x_i$ by $\min(x_i,4.5)$. The sum is still at least $4.5$. A box reaching the right endpoint in slot $i$ allows the full angular range and radial factors down to zero in that slot. Otherwise we apply Lemma~\ref{phase} using the right endpoint for $q$.

\paragraph{A direct bound.}
Given intervals for $x_i$ and $\alpha_i$, enclose $\e^{-x_i}\cos\alpha_i$ and $\e^{-x_i}\sin\alpha_i$ by monotonicity, also allowing the sine maximum at $\pi/2$. For the tail let $[l,r]$ enclose $\Re m$ and let $h$ bound $|\Im m|$ by the sum of absolute imaginary parts divided by three. Then
\begin{equation}\label{direct}
 \Re m^3\ge\min\{l^3,f(l),f(r),f(\min(r,\max(l,h)))\},
 \qquad f(v)=v^3-3vh^2 .
\end{equation}
For a negative real part one can discard the imaginary term. On the positive half-line $f$ has its minimum at $h$. The tail verifier bisects until this test suffices or the box is excluded.

\paragraph{The middle range.}
On $2^{-17}\le X\le4.5$, \texttt{verify.cpp} uses eight intervals. These enclose $X$, $q$, the three $x_i$ and the three $\alpha_i$. The redundant coordinate $X$ is important. It lets us use a narrow interval for the spline argument while retaining $X=\sum_i x_i$ in linear bounds. Initially $x_i\le X_+/i$ and $0\le\alpha_i\le\pi$. Tighten by the order, the sum and Lemma~\ref{phase}. A trial lower bound $a_i$ on $p_i$ from bisection is used only if a separate upper enclosure of $\Phi(x_{i,+},a_i,q_+)$ is below $\alpha_{i,-}$. Otherwise take $a_i=0$. The subscripts $+$ and $-$ denote upper and lower endpoints.

The program splits at spline knots and covers the full $q$ interval by the dyadic subdivisions in \texttt{jobs.txt}. There are four sign choices up to simultaneous conjugation. For each sign choice the direct bound \eqref{direct} now uses a signed interval sum for $\Im m$. A second bound uses linearization as detailed below. If any sign choice fails both tests, bisect a coordinate and verify both children.
\begin{center}
\begin{tabular}{lrrr}
\toprule
$X$ range & Jobs & Boxes visited & Maximum depth\\
\midrule
$[2^{-17},0.9]$ & 4 & 880,050 & 50\\
$[0.9,1.7]$ & 28 & 14,206,092 & 53\\
$[1.7,2.65]$ & 4 & 479,384 & 41\\
$[2.65,4.5]$ & 42 & 6,923,594 & 48\\
\bottomrule
\end{tabular}
\end{center}
Counts include internal nodes. Each accepted nonempty middle box has a lower bound above $10^{-8}$. These checks and the endpoint estimates prove \eqref{goal} and hence the three-source bound.

\subsection{How a middle box is checked}
We detail the estimates to permit independent implementation. Write $E_i=\e^{-4x_i}$. With $X,x_i,u_i$ fixed, $\cB$ is cubic in $q$. Bound it below by the smallest of its four Bernstein coefficients over the box's $q$ interval. At one index let $a,b,c$ be the corresponding coefficients of $q,q^2,q^3$. Equivalently take three numbers consisting of the two endpoints with the upper one repeated as many times as the index $0,1,2,3$. Then $a$ is their mean, $b$ the average of their three pairwise products and $c$ their product. Put
\[
 F=(1-2a,3a-4b,3a-4b,3a-9b+6c),\qquad G=(a,b,b,b-c).
\]
For $s=(1,1,J,1)$ the coefficient is exactly
\begin{align*}
 P+\sum_i d_i u_i,\quad
 P&=k-\beta(1-2a)(1-R)+\sum_{l=0}^3 F_l w_l s_l,\\
 d_i&=-\beta a R+\sum_{l=0}^3 G_l w_l' s_l+2b w_2 E_i .
\end{align*}
The minimization in $u_i$ is linear, and its two possible endpoints are $j(x_i)$ and $L(x_i,a_i)$. No assumption is made that the minimizing endpoint is the same for different $i$.

\paragraph{First-order enclosures.}
Use subscript $0$ for midpoints or values there, $\delta$ for departures, and $h_y$ for a variable's half width. Write any expression as its center value plus its linear part plus an error of absolute value at most $e$. For the splines, with cubic coefficient $p_3$ on this piece, take
\[
 e(w)=(|w_0''|/2+|p_3|h_X)h_X^2,\quad e(w')=3|p_3|h_X^2,
 \quad e(R)=\e^{-X_-}h_X^2/2,\quad e(E_i)=8\e^{-4x_{i,-}}h_{x_i}^2.
\]
Here the subscript on $w_0''$ denotes evaluation at the midpoint. For $j$ use $e(E_i)/2$ and for $L(x_i,a_i)$ use zero. Products use the following rule. If $\rho_f,\rho_g$ bound the full deviations of $f,g$ from their centers, we may take
\[
 e(fg)= |f_0|e(g)+|g_0|e(f)+\rho_f\rho_g
\]
Group common factors before taking absolute values.

Choose the lower endpoint for $u_i$ when the computed center of $d_i$ is nonnegative and the upper endpoint otherwise. With $\eta=1$ for the lower choice and $-1$ for the upper, subtract
\[
 (\rho_{d_i}-\eta d_{i,0})_+\,\sup_{\rm box}\{L(x_i,a_i)-j(x_i)\}
\]
using an upper bound for the supremum. Indeed this covers the maximum loss if $d_i$ changes sign or the center sign is uncertain.

\paragraph{Bookkeeping for the common factor.}
To see the precise grouping in the program, evaluate $P$ and the common part of $d_i$ first at fixed $J_0$. Write the latter as $D_0(X)$, and put $E(X)=2bw_2(X)$. Then
\[
 d_i=D_0(X)+E(X)E_i+bw_2'(X)\delta J.
\]
The following four terms together bound $\rho_{d_i}$.
\[
 |D_0'+E'E_{i,0}|h_X,\quad e(D_0)+e(E)E_{i,0},\quad
 \sup|E|\rho_{E_i},\quad b\sup|w_2'|\rho_J ,
\]
with derivatives evaluated at $X_0$ and suprema bounded by the first-order enclosures. For the chosen endpoint functions $v_i$ of $u_i$, set $v=\sum_i v_{i,0}$. The exact expansion is
\begin{align*}
 P+\sum_i d_i v_i={}&P(X,J_0)+v D_0(X)+E(X)\sum_i v_{i,0}E_i\\
 &+(F_2w_2+bv w_2')\delta J+\sum_i d_i\delta v_i .
\end{align*}
This gives the error terms in \texttt{verify.cpp} directly by the product rule above. The code additionally allows $1.5e(E)$ and replaces $v_{i,0}$ by the larger endpoint in the nonnegative term $e(E)\sum_i v_{i,0}E_{i,0}$.

\paragraph{The complex mean.}
Let $z_{i,0}$ denote the transform at the box center and set $m_0=\sum_i z_{i,0}/3$. With signed angle change $\delta\theta_i=\epsilon_i\delta\alpha_i$, put $h_i^2=h_{x_i}^2+h_{\alpha_i}^2$ and $r_i^+=\e^{-x_{i,-}}$. Taylor expansion along line segments gives
\[
 \rho_m=\tfrac13\sum_i r_i^+ h_i,\qquad
 \left|\delta m-\tfrac13\sum_i z_{i,0}(-\delta x_i+\ii\delta\theta_i)\right|
 \le\tfrac16\sum_i r_i^+h_i^2 .
\]
Thus in the linearization of $\Re m^3$ use the linear part
$\Re\sum_i m_0^2 z_{i,0}(-\delta x_i+\ii\delta\theta_i)$ and error
\[
 \tfrac12 |m_0|^2\sum_i r_i^+h_i^2+(3|m_0|+\rho_m)\rho_m^2 .
\]

\paragraph{The product.}
Let $h_T=\sum h_{\alpha_i}$. One bound replaces $\cos T$ by its maximum on $T_0\pm h_T$ before linearizing $-CR\cos T$ in $X$. The other uses the full linear part $C R_0(\cos T_0\,\delta X+\sin T_0\,\delta T)$ and subtracts
\[
 C\left[e(R)+\tfrac12 R_0(-\min\cos T)_+h_T^2+
 \e^{-X_-}h_X\min(2,h_T)\right] .
\]
This follows from the second derivative of $-\cos T$ and the product rule. The verifier takes the better lower bound.

\subsection{Linear constraints and arithmetic}
\paragraph{Keeping the sum constraint.}
After adding the linear parts, the attenuation terms have the form $B\delta X+\sum_i b_i\delta x_i$. For any $d$ this is at least
\[
 d\left(X_0-\sum_i x_{i,0}\right)-|B+d|h_X-\sum_i|b_i-d|h_{x_i}
\]
since $X=\sum_i x_i$. We maximize this expression over $-B,b_1,b_2,b_3$. The angle terms are bounded separately by absolute values of their coefficients times the half widths. The procedure applies to each Bernstein index. Taking the minimum over indices is valid since their basis functions are nonnegative and sum to one.

\paragraph{Arithmetic.}
The same ball operations, series bounds and arithmetic assumptions as in Section~12 apply. For the direct bound, distance to $2\pi\mathbb Z$ controls the cosine maximum. At the angular endpoint the implementation adds $10^{-14}$ to cover the tiny overhang of the interval beyond $\pi$. Approximations in \texttt{lower\_p} only propose lower limits on $p$. The certified phase calculation checks each positive proposal before use. Subdivision scores only choose which variable to bisect.

\section*{Acknowledgment}
OpenAI's ChatGPT and Codex assisted with the proofs, the computational verification and the writing.

\end{document}